\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=30mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\AtBeginDocument{%
  \begingroup
    \normalfont\normalsize
    \global\normalparindent=4\fontdimen2
  \endgroup
  \parindent=\normalparindent
  \listparindent=\normalparindent
}
\setlist{listparindent=\normalparindent}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.8em}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}.}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\makeatletter
\@ifundefined{subjclassname@2020}
  {\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathrm N}
\newcommand{\DD}{\mathrm N^*}
\newcommand{\GG}{\mathrm G}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\dV}{\,dV_z}

\hypersetup{pdftitle={The Infimum of Demailly’s Monge–Ampère Functionals for Positive Vector Bundles},
  pdfauthor={Xueyuan Wan}}
\title[The Infimum of Demailly's Monge--Amp\`ere Functionals]
{The Infimum of Demailly's Monge--Amp\`ere Functionals for Positive Vector Bundles}
\author{Xueyuan Wan}
\address{Xueyuan Wan: Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing 400054, China}
\email{xwan@cqut.edu.cn}
\date{December 11, 2026}

\begin{document}
\begin{abstract}
In this paper, we answer a question of Demailly on the Monge--Amp\`ere functionals for positive vector bundles.
For a holomorphic vector bundle of rank at least two over a compact complex manifold of positive dimension, we prove that the infimum of each functional is zero whenever the corresponding class of positive metrics is nonempty.
More precisely, given a Nakano-positive, dual Nakano-positive or Griffiths-positive Hermitian metric $h$, we approximate it in the $C^1$ topology by metrics $h_j$ with the same positivity property. Moreover, $\det h_j=\det h$ for every $j$ and
the corresponding Monge--Amp\`ere integrals of $h_j$ tend to zero.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $L$ be a holomorphic line bundle over a compact complex manifold $X$ of dimension $n\geq 1$. For any Hermitian metric $h$ on $L$ with positive Chern curvature $\Theta_h$, one has
\[
 \frac{1}{n!}\int_X\left(\frac{\Theta_h}{2\pi}\right)^n
 =\frac{1}{n!}\big\langle c_1(L)^n,[X]\big\rangle.
\]
So the Monge--Amp\`ere integral depends only on the first Chern class of $L$.

Let $E$ be a holomorphic vector bundle of rank $r>1$ over $X$. In this case the Chern curvature $\Theta_h$ of a Hermitian metric $h$ is an endomorphism-valued form. In \cite[(2.1)--(2.3)]{Dem22}, Demailly introduced three Monge--Amp\`ere densities $\Phi_P(\Theta_h)$. Here the symbols $P=\NN,\DD,\GG$ stand for Nakano, dual Nakano and Griffiths positivity, respectively. For each $P$, denote by $\HH_P(E)$ the set of all smooth Hermitian metrics on $E$ with strictly $P$-positive curvature. Set
\begin{equation}\label{eq:functional}
  J_P(h)=\frac{1}{(2\pi)^n}\int_X\Phi_P(\Theta_h),
  \qquad h\in\HH_P(E).
\end{equation}
For a line bundle, all three integrals coincide with the intersection number given above. Demailly \cite[Complements~2.10(d), (2.13)--(2.16)]{Dem22} suggested that if $r>1$ and $\HH_P(E)$ is nonempty, then
\begin{equation}\label{eq:question}
                 \inf_{h\in\HH_P(E)}J_P(h)=0.
\end{equation}
In this paper, we prove \eqref{eq:question}.

Griffiths asked whether every ample vector bundle admits a Griffiths-positive Hermitian metric \cite[Problem~(0.9)]{Gri69}. In connection with this problem, Demailly introduced the Monge--Amp\`ere integral for dual Nakano-positive metrics and considered its infimum \cite[\S3, Remarks~3.2(c)]{Dem21}. Later on, for each of the three notions of positivity, he defined the Monge--Amp\`ere volume of $E$ to be the supremum of $J_P$ and gave a topological upper bound for this volume \cite[Definition~2.6 and Corollary~2.7]{Dem22}. As for the infimum of $J_P$, Demailly considered the following example.

Let $E=L_1\oplus\cdots\oplus L_r$ be a direct sum of positive line bundles. Let $h_j$ be a Hermitian metric of positive curvature on $L_j$ and $h$ the orthogonal direct sum of these metrics. Fix a smooth positive volume form $dV$ and write $(\Theta_{h_j}/2\pi)^n/n!=f_j\,dV$. Then one has (see \cite[Complements~2.10(d), (2.14)--(2.15)]{Dem22})
\begin{equation}\label{eq:split}
 \begin{aligned}
 J_{\NN}(h)=J_{\DD}(h)&=\int_X(f_1\cdots f_r)^{1/r}\,dV,\\
 J_{\GG}(h)&=\int_X\min_{1\le j\le r} f_j\,dV.
 \end{aligned}
\end{equation}
In fact, let $Q_j$ denote the matrix of $\Theta_{h_j}/(2\pi)$ in local holomorphic coordinates. Both Nakano determinants of the normalized curvature are equal to $\prod_j\det Q_j$ by the direct sum decomposition. For a unit vector $v$ in a unitary frame adapted to this decomposition, the matrix occurring in the Griffiths density is $\sum_j |v^j|^2 Q_j$. By the concavity of $\log\det$, one has
\[
 \det\Big(\sum_j |v^j|^2 Q_j\Big)
 \geq \prod_j(\det Q_j)^{|v^j|^2}
 \geq \min_j\det Q_j .
\]
Equality holds throughout for a unit vector in a summand for which $\det Q_j$ is minimal.

Note that $\Theta_{h_j}/(2\pi)$ is a K\"ahler form. By Yau's theorem \cite[Theorem~1]{Yau78}, the functions $f_j$ can be prescribed independently, provided that each $f_j$ is smooth and strictly positive and its integral on each connected component of $X$ remains unchanged. In fact, the K\"ahler form $\Theta_{h_j}/(2\pi)+\ii\partial\bar\partial u_j$ obtained by solving the Monge--Amp\`ere equation is just the normalized curvature of $e^{-2\pi u_j}h_j$.

Suppose first that $X$ is connected. Set $V=\int_X dV$ and $d_j=\langle c_1(L_j)^n,[X]\rangle/n!$. Let $g_j$ be smooth nonnegative functions supported in pairwise disjoint coordinate balls such that $\int_X g_j\,dV=1$ for any $j$. For $0<s<1$, set
\[
                 f_{j,s}=d_j\big((1-s)g_j+s/V\big).
\]
Then $f_{j,s}>0$ and $\int_X f_{j,s}\,dV=d_j$. At any point of $X$ at most one of the functions $g_j$ is nonzero. Since $r\ge2$, both the geometric mean and the minimum of the $f_{j,s}$ tend to zero at each point as $s\to0$. Both are uniformly bounded, so the integrals in \eqref{eq:split} tend to zero by dominated convergence. Applying the same argument to each connected component, one obtains \eqref{eq:question} for a direct sum of positive line bundles, as observed by Demailly.

In general we have no such decomposition into line bundles. We shall prove the following result, keeping the metric on the determinant bundle fixed.

\begin{theorem}\label{th:main}
Let $E$ be a holomorphic vector bundle of rank $r\geq2$ on a compact complex manifold $X$ of dimension $n\geq1$. Fix $P\in\{\NN,\DD,\GG\}$ and $h_0\in\HH_P(E)$. Then there is a sequence of metrics $h_\ell\in\HH_P(E)$ such that
\begin{equation}\label{eq:main}
    \det h_\ell=\det h_0,\qquad h_\ell\longrightarrow h_0\text{ in }C^1,
    \qquad J_P(h_\ell)\longrightarrow 0.
\end{equation}
In particular, \eqref{eq:question} holds for each nonempty positivity class $\HH_P(E)$. No metric in this class attains the infimum of $J_P$.
\end{theorem}

Here $\det h$ denotes the metric induced by $h$ on $\det E$. As its curvature is $\tr_E\Theta_h$, one has $\tr_E\Theta_{h_\ell}=\tr_E\Theta_{h_0}$ for any $\ell$. The sequence is constructed separately for each $P$. In particular, in the Griffiths case we only require the curvature of $h_0$ to be positive on nonzero decomposable tensors.

We first consider the trivial holomorphic vector bundle of rank two over the unit disc with the Hermitian metric $h_0=e^{-|z|^2}I_2$. Let $x=\operatorname{Re}z$. For any smooth real-valued function $f$ of period one, set
\[
 q_\varepsilon=4\varepsilon^2 f(x/\varepsilon),\qquad
 h_\varepsilon=e^{-|z|^2}
 \begin{pmatrix}e^{-q_\varepsilon}&0\\0&e^{q_\varepsilon}\end{pmatrix}.
\]
The two metrics induce the same metric on the determinant bundle. For any fixed $f$, one has $q_\varepsilon=O(\varepsilon^2)$ and $dq_\varepsilon=O(\varepsilon)$. So $h_\varepsilon\to h_0$ in $C^1$. To compute the curvature, note that
\[
 \partial_z\partial_{\bar z}q_\varepsilon
 =\tfrac14\,\partial_x^2q_\varepsilon=f''(x/\varepsilon).
\]
Set $t=f''(x/\varepsilon)$. The curvature coefficients of the two line bundles, both equal to $1$ for the original metric, are now $1+t$ and $1-t$, respectively. Their sum is still equal to $2$ and the metric is positive if and only if $-1<t<1$.

Now we choose $f$ as follows. Let $\eta>0$ be sufficiently small. For $f''$ we take the convolution of an even mollifier with the periodic function equal to $1-\eta$ on the first half of each period and to $-1+\eta$ on the second half. Then $f''$ has mean zero and $|f''|\le 1-\eta$ (see Lemma~\ref{lem:profile}). Except on two arbitrarily short intervals in each period, one of the two curvature coefficients is $\eta$ and the other is $2-\eta$. So their geometric mean and their minimum are $\sqrt{\eta(2-\eta)}$ and $\eta$, respectively. By definition, these are just the coefficients of $\Phi_{\NN}=\Phi_{\DD}$ and $\Phi_{\GG}$ with respect to $\ii\,dz\wedge d\bar z$. On the two remaining intervals the coefficients of the three densities are bounded from above by $1$. Thus we may first choose $f$ so that all three densities are small outside these intervals and then take $\varepsilon$ sufficiently small so that $h_\varepsilon$ is arbitrarily close to $h_0$ in $C^1$.

For a general holomorphic vector bundle, we make the above change of metric in two directions of a local $h_0$-orthonormal frame. In this case the interval of values of $t$ for which the curvature is positive at the center of the coordinate neighborhood need not be symmetric about the origin. We move both endpoints slightly towards the origin to allow for the variation of the curvature and the terms involving derivatives of the cutoff function. For any $t$ in the smaller interval, its product with a cutoff function taking values in $[0,1]$ still belongs to this interval since it contains the origin.

For the natural $L^2$ metrics on direct image bundles, Finski obtained asymptotic formulas for the dual Nakano and Nakano integrals for large tensor powers \cite[Theorem~1.1 and Remark~1.2]{Fin22}. If the base is of dimension $n$, the integral in \cite[(1.1)--(1.2)]{Fin22} is $n!J_P(h)$ in our notation. Pan proved that on a connected base any smooth positive volume form can be realized, up to a constant multiple, as the Nakano density of a metric conformal to a given Nakano-positive metric $h_0$ \cite[Theorem~1.1(2)]{Pan26}. Note that for a conformal change of metric the condition $\det(e^{-u}h_0)=\det h_0$ implies $u=0$. In the proof of Theorem~\ref{th:main}, we vary the metric in two fiber directions with opposite signs.

In Section~\ref{sec:forms}, we give some pointwise estimates for the three densities. By using these estimates and the local curvature formula obtained in Section~\ref{sec:local}, we construct in Section~\ref{sec:proof} the required sequence of metrics on $X$.

\section{The curvature densities and a line in the positive cone}\label{sec:forms}

\subsection{Conventions}
Let $D_h$ be the Chern connection and set $\Theta_h=\ii D_h^2$. In terms of local holomorphic coordinates, we write
\[
          \Theta_h=\ii\sum_{j,k=1}^n R_{j\bar k}\,dz^j\wedge d\bar z^k,
 \qquad dV_z=\bigwedge_{j=1}^n(\ii\,dz^j\wedge d\bar z^j).
\]
We take the Hermitian inner product to be linear in the first variable. With respect to an $h$-orthonormal frame $(e_a)_{a=1}^r$, set $c_{j\bar k a\bar b}=h(R_{j\bar k}e_a,e_b)$. Define a Hermitian form $A$ on $\C^n\otimes\C^r$ by
\[
     A[u]=\sum_{j,k,a,b}c_{j\bar k a\bar b}u^{ja}\overline{u^{kb}}.
\]
The metric is called Nakano positive if $A>0$. By interchanging the two fiber indices $a$ and $b$ of $A$, we get the Hermitian form $A^\Gamma$ on $\C^n\otimes(\C^r)^*$ corresponding to $-\Theta_{h^*}$. The metric is called dual Nakano positive if $A^\Gamma>0$. For any $v\in\C^r$, denote by $A_v$ the Hermitian form on $\C^n$ given by $A_v[\xi]=A[\xi\otimes v]$. The metric is called Griffiths positive if $A_v>0$ for any unit vector $v\in\C^r$. See \cite[Definition~1.5]{Dem22} and Griffiths \cite[(1.16)]{Gri69}. Nakano's form $\chi$ in \cite[\S2, (2.4)--(2.5), (2.9)--(2.10)]{Nak55} is $-\Theta_h/(2\pi)$ in our notation.

With respect to the above coordinates and frame, the three densities introduced by Demailly \cite[(2.1)--(2.3)]{Dem22} are given by
\begin{equation}\label{eq:densities}
 \begin{aligned}
 \Phi_{\NN}(\Theta_h)&=(\det A)^{1/r}\dV,\qquad
 \Phi_{\DD}(\Theta_h)=(\det A^\Gamma)^{1/r}\dV,\\
 \Phi_{\GG}(\Theta_h)&=\min_{|v|=1}\det A_v\dV .
 \end{aligned}
\end{equation}
A unitary change of frame leaves these expressions invariant. Under a change of tangent basis by a matrix $J$, $\det A$ and $\det A^\Gamma$ are multiplied by $|\det J|^{2r}$, and each $\det A_v$ is multiplied by $|\det J|^2$. So the $r$th roots of the first two determinants are multiplied by the same factor $|\det J|^2$ as $\det A_v$. Since $\dV$ is multiplied by $|\det J|^{-2}$ in the dual basis, the three densities in \eqref{eq:densities} are well defined. They are homogeneous of degree $n$ in $\Theta_h$. By compactness of the unit sphere, the minimum in the last formula is attained and depends continuously on the curvature coefficients.

\begin{proposition}[{\cite[Proposition~2.5(a)--(c)]{Dem22}}]\label{pr:bound}
Let $h\in\HH_P(E)$ and set $\omega_h=\tr_E\Theta_h$. Then $\omega_h$ is a K\"ahler form and
\begin{equation}\label{eq:tracebound}
                 0<\Phi_P(\Theta_h)\leq \frac{1}{r^n}\frac{\omega_h^n}{n!}.
\end{equation}
\end{proposition}

\begin{proof}
Both Nakano positivity and dual Nakano positivity imply Griffiths positivity. In fact, let $v^\flat=h(\,\cdot\,,v)$. The components of $v^\flat$ with respect to the dual frame are $\overline{v^a}$, so that $A^\Gamma[\xi\otimes v^\flat]=A[\xi\otimes v]$. Thus for any orthonormal basis $(e_a)$ of the fiber, one has $A_{e_a}>0$ for each $a$. Since the matrix of $\omega_h$ is $\sum_a A_{e_a}$, $\omega_h$ is positive. It is also closed, being the curvature form of $(\det E,\det h)$.

For any $x\in X$, take local holomorphic coordinates such that the matrix of $\omega_h$ at $x$ is $I_n$. Since $dV_z=\omega_h^n/n!$ at $x$, it suffices to bound the coefficient of $dV_z$ in \eqref{eq:densities} by $r^{-n}$. By taking the trace of $\sum_a A_{e_a}=I_n$, we get
\[
 \sum_{a=1}^r\tr A_{e_a}=\sum_{a=1}^r\sum_{j=1}^n c_{j\bar j a\bar a}=n.
\]

Set $K=A$ in the Nakano case and $K=A^\Gamma$ in the dual Nakano case. The above sum is just $\tr K$, as the diagonal entries are unchanged by interchanging the two fiber indices. So the arithmetic mean of the $nr$ positive eigenvalues of $K$ is $n/(nr)=1/r$. By the arithmetic--geometric mean inequality, their geometric mean is at most $1/r$, and hence
\[
 (\det K)^{1/r}=\big((\det K)^{1/(nr)}\big)^n\leq r^{-n}.
\]

In the Griffiths case, $A$ need not be positive definite. We apply the same inequality to one of the positive definite matrices $A_{e_a}$. Since the sum of the $r$ traces $\tr A_{e_a}$ is $n$, at least one of them is at most $n/r$, say $\tr A_{e_1}$. Then the arithmetic mean of the $n$ eigenvalues of $A_{e_1}$ is at most $1/r$. Taking $v=e_1$ in the definition of the Griffiths density, we obtain
\[
 \min_{|v|=1}\det A_v \leq \det A_{e_1}
 \leq \left(\frac{\tr A_{e_1}}{n}\right)^n\leq r^{-n}.\qedhere
\]
\end{proof}

\subsection{Two boundary points}
Assume $r\ge2$ and fix $P$. Let $K=A^\Gamma$ in the dual frame if $P=\DD$ and $K=A$ in the other two cases. Denote by $\mathcal U_P$ the unit sphere of the corresponding tensor product in either Nakano case, and the set $\{\xi\otimes v:|\xi|=|v|=1\}$ in the Griffiths case. The latter is compact, being the image of the product of two unit spheres under the map $(\xi,v)\mapsto\xi\otimes v$. We define $\mu_P$ for any Hermitian form $K$ on the corresponding tensor product, and $F_P$ on the closed cone $\mu_P(K)\ge0$ by
\[
   \mu_P(K)=\min_{u\in\mathcal U_P} K[u], \qquad
   F_P(K)=
   \begin{cases}
      (\det K)^{1/r} & (P=\NN,\DD),\\
      \min_{|v|=1}\det K_v & (P=\GG).
   \end{cases}
\]
On the boundary $\mu_P(K)=0$ of the cone $\mu_P(K)\geq0$, one has $F_P(K)=0$ (see \cite[Complements~2.10(f)]{Dem22}). In fact, in either Nakano case, the smallest eigenvalue of $K$ is zero. In the Griffiths case, each $K_v$ is positive semidefinite and, by compactness, there exist unit vectors $\xi,v$ such that $K_v[\xi]=0$. Hence this $K_v$ is singular and $\min_{|w|=1}\det K_w=0$.

As in the example on the unit disc, we change the curvature in two fiber directions by opposite amounts. To restrict the change to the first tangent direction, let $E_{11}=\diag(1,0,\ldots,0)$ on $\C^n$ and set
\begin{equation}\label{eq:direction}
      S=\diag(1,-1,0,\ldots,0),\qquad B=E_{11}\otimes S .
\end{equation}
Note that $B^\Gamma=B$ and $\tr_E B=0$. For any interior point $K$ of the cone, the line $K+tB$ meets the boundary on both sides of this point. In fact, the function
\[
        B[\xi\otimes v]=|\xi^1|^2\big(|v^1|^2-|v^2|^2\big)
\]
takes both positive and negative values on the set of unit decomposable tensors.

\begin{lemma}\label{lem:pencil}
Suppose $\mu_P(K)\ge m>0$ and $\|K\|\le M$, where $\|\cdot\|$ is the operator norm for the Euclidean metrics. The set of $t\in\R$ for which $\mu_P(K+tB)>0$ is an interval $(\alpha,\beta)$ whose endpoints satisfy
\[
             -M\le\alpha\le-m<0<m\le\beta\le M.
\]
Fix $0<\eta<1$ and let $D$ be a Hermitian form with $\|D\|\le\eta m/2$. For every $t\in[(1-\eta)\alpha,(1-\eta)\beta]$ we have
\[
  \mu_P(K+tB)\ge\eta m,\qquad \mu_P(K+tB+D)\ge\eta m/2.
\]
If $t$ is either endpoint of this smaller interval, the form $L=K+tB+D$ satisfies
\begin{equation}\label{eq:endbound}
  F_P(L)\le C\begin{cases}
                 \eta^{1/r} &(P=\NN,\DD),\\
                 \eta       &(P=\GG),
             \end{cases}
\end{equation}
where $C$ depends only on $M,n,r$.
\end{lemma}

\begin{proof}
Set $g(t)=\mu_P(K+tB)$. For any $u\in\mathcal U_P$, the function $K[u]+tB[u]$ is affine in $t$, with slope of absolute value at most $\|B\|=1$. The minimum $g$ is therefore concave and satisfies $|g(t)-g(s)|\le |t-s|$. In particular, $g(t)\ge g(0)-|t|\ge m-|t|$.

Taking the tensor products of the first tangent basis vector with the first two fiber basis vectors, we get two elements $u_+,u_-\in\mathcal U_P$ such that $B[u_+]=1$ and $B[u_-]=-1$. So
\[
 g(t)\le\min\{K[u_+]+t,K[u_-]-t\}\le M-|t|.
\]
By continuity and concavity, the set where $g>0$ is an open interval $(\alpha,\beta)$. From the above two inequalities, one has $(-m,m)\subseteq(\alpha,\beta)\subseteq(-M,M)$.

We now shrink $[\alpha,\beta]$ towards the origin. For $\eta$ as in the lemma, write $t=(1-\eta)s$ with $\alpha\le s\le\beta$. Then
\[
 K+tB=\eta K+(1-\eta)(K+sB).
\]
Evaluated on any $u\in\mathcal U_P$, the first term on the right is at least $\eta m$ and the second is nonnegative, since $g(s)\ge0$. So $\mu_P(K+tB)\ge\eta m$. The second estimate follows by adding $D$, whose absolute value on any such $u$ is bounded by $\|D\|\le\eta m/2$.

Now let $s=\alpha$ or $s=\beta$. By continuity, $g(s)=0$. Since $\mathcal U_P$ is compact, there exists $u_*\in\mathcal U_P$ such that $(K+sB)[u_*]=0$. Evaluating the above identity on $u_*$, we get
\[
 (K+tB)[u_*]=\eta K[u_*]\le\eta M.
\]
Since $|t|\le M$ and $m\le M$, the form $L=K+tB+D$ satisfies
\begin{equation}\label{eq:rayleigh}
 L[u_*]\le\eta M+\|D\|\le\tfrac32\eta M,\qquad
 \|L\|\le M+|t|+\|D\|\le3M.
\end{equation}

In either Nakano case, $L$ is positive definite and its smallest eigenvalue is at most $L[u_*]$. Bounding the other $nr-1$ eigenvalues by $\|L\|$ and taking the $r$th root of the product, we get
\[
 F_P(L)=(\det L)^{1/r}
 \le \big((\tfrac32\eta M)(3M)^{nr-1}\big)^{1/r}
 = (3M)^n(\eta/2)^{1/r}.
\]

In the Griffiths case, write $u_*=\xi_*\otimes v_*$ for some unit vectors $\xi_*,v_*$. Consider the positive definite $n\times n$ matrix $L_{v_*}$. Its smallest eigenvalue is at most $L_{v_*}[\xi_*]=L[u_*]$, and each eigenvalue is bounded by $\|L\|$ since $|\xi\otimes v_*|=|\xi|$. So
\[
 F_{\GG}(L)\le\det L_{v_*}\le(\tfrac32\eta M)(3M)^{n-1}
 = (3M)^n\eta/2.
\]
This proves \eqref{eq:endbound} with $C=(3M)^n$ in all three cases.
\end{proof}

\section{A local change of Hermitian metric}\label{sec:local}

Let us fix a local holomorphic frame of $E$ over a coordinate ball. Denote by $H$ the matrix of a Hermitian metric $h$ with respect to this frame, i.e.\ $h(v,w)=w^*Hv$ for any two column vectors $v$ and $w$. Then the coefficients of the Chern connection and its curvature are given by
\begin{equation}\label{eq:chern}
   \Gamma_j(H)=H^{-1}\partial_j H,\qquad
   R_{j\bar k}(H)=-\partial_{\bar k}\Gamma_j(H).
\end{equation}
For the second-order terms in the linearization of the curvature, see \cite[(3.10$'$)]{Dem22}. As in the example on the disc, the second derivatives need not be small. We compute their coefficients directly for the following change of metric.

Let $H_0$ be the matrix of the given metric and $W=H_0^{1/2}$ its positive square root. For any smooth real-valued function $q$, set
\begin{equation}\label{eq:metric}
       H_q=W e^{-qS} W,\qquad U_q=W^{-1} e^{qS/2}.
\end{equation}
Since $U_q^*H_q U_q=I_r$, the columns of $U_q$ give a smooth unitary frame for $H_q$. Moreover, $\det H_q=\det H_0$ as $\tr S=0$. We compute the curvature in the holomorphic frame by \eqref{eq:chern} and express it in the unitary frame $U_q$. With our convention for the Hermitian inner product, one has
\[
 A(q)=\big(c_{j\bar k a\bar b}(q)\big)_{(j,a),(k,b)},\qquad
 c_{j\bar k a\bar b}(q)=\big(U_q^{-1}R_{j\bar k}(H_q)U_q\big)_{ba}.
\]

\begin{lemma}\label{lem:curvature}
Fix a compact subset of the coordinate ball. On this subset, at every point where $|q|\le1$, we have
\begin{equation}\label{eq:expansion}
  A(q)=A(0)+(\partial_j\partial_{\bar k}q)_{j,k}\otimes S+D_q,
  \qquad \|D_q(x)\|\le C\big(|q(x)|+|dq(x)|\big).
\end{equation}
The constant $C$ depends only on the compact subset, the coordinates, the chosen holomorphic frame and $h_0$. In particular, it is independent of the second derivatives of $q$. The same estimate holds after partial transposition in the fiber, with a possibly different constant.
\end{lemma}

\begin{proof}
Set $C_j=W^{-1}\partial_j W$. By differentiating $H_q$ in the holomorphic frame, we get
\begin{equation}\label{eq:connection-diff}
 \Gamma_j(H_q)-\Gamma_j(H_0)
  =-(\partial_j q) W^{-1}SW
    +W^{-1}\big(e^{qS}C_j e^{-qS}-C_j\big)W .
\end{equation}
Denote by $T_j(x,q)$ the second term on the right-hand side. Note that $T_j(x,0)=0$ for any $x$. By smoothness, for $|q|\le1$ both $T_j$ and its $x$-derivatives at fixed $q$ are bounded by $C|q|$. Since $\partial_q T_j$ is bounded, one has by the chain rule
\[
 \big|\partial_{\bar k}(T_j(x,q(x)))\big|\le C(|q|+|dq|).
\]
Applying $-\partial_{\bar k}$ to both sides of \eqref{eq:connection-diff} and using the above estimate, we obtain
\[
 R_{j\bar k}(H_q)
  =R_{j\bar k}(H_0)+(\partial_j\partial_{\bar k}q)W^{-1}SW
           +O(|q|+|dq|).
\]
With respect to the frame $U_q$, the coefficient of the second derivative is exactly $S$. In fact, $U_q^{-1}(W^{-1}SW)U_q=S$, and the two matrices obtained by conjugating $R_{j\bar k}(H_0)$ by $U_q$ and $U_0$ differ by $O(|q|)$. Since $S$ is real and diagonal, we get \eqref{eq:expansion} by taking the matrix entries as above. The same estimate holds after partial transposition in the fiber, as this is a fixed linear map on a finite-dimensional space and leaves the second-order term unchanged.
\end{proof}

In the example on the disc the two values taken by the second derivative outside the transition intervals have the same absolute value. We now allow any two values of opposite sign. M\"uller and \v{S}ver\'ak used such a periodic function for $a=-\lambda$ and $b=1-\lambda$. We include the proof to give the uniform bounds needed below.

\begin{lemma}[{\cite[proof of Lemma~6.2, p.~409]{MS99}}]\label{lem:profile}
Let $a<0<b$ and $0<\tau<1$. There exists a smooth real-valued function $f$ of period one such that $a\le f''\le b$ and
\[
        \big|\{s\in\T:f''(s)\notin\{a,b\}\}\big|<\tau,
        \qquad \T=\R/\mathbb Z .
\]
Here $|\cdot|$ denotes normalized length on $\T$. The $C^0$ norms of $f$, $f'$, and $f''$ are bounded by a constant depending only on $\max(|a|,b)$.
\end{lemma}

\begin{proof}
On $\T$, let $g$ be the function equal to $a$ on an interval of length $b/(b-a)$ and to $b$ on its complement. Then $g$ has mean zero. Take $\rho>0$ such that $4\rho<\tau$ and convolve $g$ on $\T$ with a smooth nonnegative function of integral one supported in $(-\rho,\rho)$. The resulting function $p$ has mean zero, satisfies $a\leq p\leq b$ and coincides with $g$ outside the $\rho$-neighborhoods of the two points of discontinuity of $g$.

Since $p$ has mean zero, we can integrate it twice on $\T$ by taking at each step the primitive of mean zero. Denote the second primitive by $f$. Then $f''=p$. For any differentiable function $u$ of period one and mean zero, one has $\|u\|_\infty\leq\|u'\|_\infty$. Applying this inequality to $f'$ and then to $f$, we obtain the required bounds.
\end{proof}

Let $\chi$ be a smooth cutoff function with compact support in the coordinate ball such that $0\le\chi\le1$. Set $x^1=\operatorname{Re}z^1$. For any $\theta\in\T$, let
\begin{equation}\label{eq:oscillation}
     q_{\varepsilon,\theta}=4\varepsilon^2\chi f(x^1/\varepsilon+\theta).
\end{equation}
For fixed $\chi$, one has
\[
 \|q_{\varepsilon,\theta}\|_\infty=O(\varepsilon^2),\qquad
 \|dq_{\varepsilon,\theta}\|_\infty=O(\varepsilon).
\]
Since $\partial_j x^1=\delta_{j1}/2$, by differentiating twice we get
\[
 \partial_j\partial_{\bar k}q_{\varepsilon,\theta}
 =\chi f''\delta_{j1}\delta_{k1}
     +2\varepsilon f'\big((\partial_j\chi)\delta_{k1}
                     +(\partial_{\bar k}\chi)\delta_{j1}\big)
     +4\varepsilon^2 f\,\partial_j\partial_{\bar k}\chi ,
\]
where $f$, $f'$ and $f''$ are evaluated at $x^1/\varepsilon+\theta$. All the terms involving derivatives of $\chi$ are $O(\varepsilon)$.

Set $K(q)=A(q)^\Gamma$ in the dual Nakano case and $K(q)=A(q)$ in the other two cases. From Lemma~\ref{lem:curvature} and \eqref{eq:direction}, we obtain
\begin{equation}\label{eq:osc-curv}
  K(q_{\varepsilon,\theta})
    =K(0)+\chi f''(x^1/\varepsilon+\theta)B+D_{\varepsilon,\theta},
       \qquad \|D_{\varepsilon,\theta}\|_\infty\le C\varepsilon
\end{equation}
for any sufficiently small $\varepsilon>0$. From \eqref{eq:metric}, we also have $\|H_{q_{\varepsilon,\theta}}-H_0\|_{C^1}\le C\varepsilon$ and $H_{q_{\varepsilon,\theta}}=H_0$ outside the support of $\chi$. Here the constants may depend on the cutoff function and $\|f\|_{C^2}$, but are independent of $\varepsilon$ and $\theta$.

\section{Proof of Theorem~\ref{th:main}}\label{sec:proof}

Fix $P$ and let $h_0\in\HH_P(E)$. Set
\[
             \omega=\Theta_{\det h_0}=\tr_E\Theta_{h_0},
             \qquad d\nu=\omega^n/n!.
\]
By Proposition~\ref{pr:bound}, $\nu$ is a smooth positive measure. Fix smooth background metrics and a connection to define the $C^1$ norm. For any $\epsilon_0,\delta>0$, we shall construct a Hermitian metric $h\in\HH_P(E)$ satisfying
\[
             \det h=\det h_0,\qquad
             \|h-h_0\|_{C^1}<\delta,\qquad J_P(h)<\epsilon_0.
\]

\subsection{Choice of coordinate sets}
Take a finite covering of $X$ by coordinate balls over which the bundle is holomorphically trivial. In each ball take a relatively compact open subset so that these subsets still cover $X$. Denote by $K(0)$ the curvature matrix in the smooth frame $H_0^{-1/2}$, with the convention of Section~\ref{sec:forms}. By compactness, there exist constants $m,M,\Lambda>0$ such that on the closure of each of these subsets one has
\begin{equation}\label{eq:atlas}
       \mu_P(K(0))\ge m,\qquad \|K(0)\|\le M,\qquad dV_z\le\Lambda\,d\nu .
\end{equation}
In what follows we restrict the coordinates and frames to smaller sets, keeping the same constants.

Fix $0<\eta<1$. Cover $X$ by finitely many open sets $U_i$, each relatively compact in one of the above subsets. By continuity of $K(0)$, we can take the sets sufficiently small and choose points $y_i\in U_i$ such that
\begin{equation}\label{eq:freeze}
       K_i=K(0)(y_i),\qquad
       \sup_{x\in U_i}\|K(0)(x)-K_i\|<\eta m/4 .
\end{equation}
For each $i$, denote by $\alpha_i,\beta_i$ the endpoints of the interval in Lemma~\ref{lem:pencil} corresponding to $K_i$. Set $a_i=(1-\eta)\alpha_i$ and $b_i=(1-\eta)\beta_i$. Given $0<\tau<1$, choose the periodic function $f_i$ by applying Lemma~\ref{lem:profile} to this last pair of numbers. Then
\[
        T_i=\{s\in\T:f_i''(s)\notin\{a_i,b_i\}\},\qquad |T_i|<\tau .
\]

We shall vary the metric on mutually disjoint open subsets of the $U_i$. For this purpose we may leave out a set of small $\nu$-measure, since by Proposition~\ref{pr:bound} one has $\Phi_P(\Theta_h)\le r^{-n}\,d\nu$ for any $h\in\HH_P(E)$ with $\det h=\det h_0$.

Number the open sets $U_1,\ldots,U_N$. Then $X$ is the disjoint union of the Borel sets
\[
 V_i=U_i\setminus\bigcup_{j<i}U_j.
\]
For distinct indices the distance between $V_i$ and $V_j$ may be zero. We therefore take a compact subset of $V_i$ at positive distance from the complement of $U_i$. Let $d$ be a distance inducing the topology of $X$ and, for $\rho>0$, set
\[
 C_i(\rho)=\{x\in V_i:d(x,X\setminus U_i)\ge\rho\}.
\]
The set $C_i(\rho)$ is compact, being the difference of the closed set $\{x\in X:d(x,X\setminus U_i)\ge\rho\}$ and the open set $\bigcup_{j<i}U_j$. As each point of $V_i$ is interior to $U_i$, the sets $C_i(\rho)$ increase to $V_i$ as $\rho$ decreases to zero. Since $\nu(X)<\infty$, we have $\nu(V_i\setminus C_i(\rho))\to0$. Given $\sigma>0$, we may take $\rho$ sufficiently small and set $C_i=C_i(\rho)$ so that $\nu(V_i\setminus C_i)<\sigma/N$ for each $i$. Hence
\begin{equation}\label{eq:cores}
 \nu\Big(X\setminus\bigcup_{i=1}^N C_i\Big)
 =\sum_{i=1}^N\nu(V_i\setminus C_i)<\sigma.
\end{equation}

We omit the empty $C_i$. For $i<j$, $C_j$ lies outside $U_i$ and hence $d(C_i,C_j)\ge\rho$. Thus the open $\rho/3$-neighborhoods $W_i$ of the $C_i$ are mutually disjoint and $\overline{W_i}\subset U_i$. Take a cutoff function $\chi_i\in C_c^\infty(W_i)$ such that $0\le\chi_i\le1$ and $\chi_i=1$ in a neighborhood of $C_i$. The cutoff leaves the oscillation unchanged on $C_i$ and makes it vanish near the boundary of $W_i$.

\subsection{Positivity and the choice of phases}
We first show that for sufficiently small wavelengths the curvature remains positive for all phases. The choice of the phases will be used only to apply \eqref{eq:endbound} on most of each $C_i$.

On $W_i$, let $x_i^1$ denote the real part of the first coordinate. For any $\varepsilon_i>0$ and $\theta_i\in\T$, set
\[
 q_i=4\varepsilon_i^2\chi_i f_i\big(x_i^1/\varepsilon_i+\theta_i\big),\qquad
 t_i=\chi_i f_i''\big(x_i^1/\varepsilon_i+\theta_i\big).
\]
Let $h$ be the Hermitian metric given on $W_i$ by the matrix $H_{q_i}$ in \eqref{eq:metric} and put $h=h_0$ elsewhere. It is smooth since $\chi_i$ vanishes in a neighborhood of the boundary of $W_i$. Moreover, $\det h=\det h_0$ since $\tr S=0$.

To compare $K(q_i)$ with $K_i+t_i B$, note that by \eqref{eq:freeze} we have $\|K(0)(x)-K_i\|<\eta m/4$. For fixed cutoff functions, the remainder in \eqref{eq:osc-curv} and the local $C^1$ norm of the variation of the metric are both $O(\varepsilon_i)$ uniformly in the phases. On our fixed finite cover the local $C^1$ norms control the global norm. Since the supports are mutually disjoint, we may take the $\varepsilon_i$ sufficiently small so that
\[
 \|h-h_0\|_{C^1}<\delta,\qquad
 \|D_{\varepsilon_i,\theta_i}\|_\infty\le\eta m/4
\]
for any choice of the phases. Combining the above estimates, we get on $W_i$
\begin{equation}\label{eq:frozen-matrix}
 K(q_i)(x)=K_i+t_i(x)B+D_i(x),\qquad \|D_i(x)\|\le\eta m/2,
\end{equation}
where $D_i(x)=K(0)(x)-K_i+D_{\varepsilon_i,\theta_i}(x)$. Here the matrix is taken with respect to the frame $U_{q_i}$, or to its dual when $P=\DD$.

Since $0\le\chi_i\le1$, the product of $\chi_i$ with any value of $f_i''$ lies between that value and zero. As $a_i<0<b_i$ and $a_i\le f_i''\le b_i$, one has $t_i(x)\in[a_i,b_i]$ on $W_i$. By Lemma~\ref{lem:pencil},
\[
 \mu_P(K(q_i)(x))
 \ge \mu_P(K_i+t_i(x)B)-\|D_i(x)\|
 \ge \eta m-\frac{\eta m}{2}>0.
\]
Outside the union of the $W_i$, we have $h=h_0$. Hence $h\in\HH_P(E)$ for all phases.

For positivity we used only the fact that $t_i\in[a_i,b_i]$. To apply \eqref{eq:endbound}, we want $t_i$ to take one of the two values $a_i$ and $b_i$ on most of $C_i$. Fix $\varepsilon_i$ and let the phase $\theta$ vary in $\T$. Since $\chi_i=1$ on $C_i$, the set of points of $C_i$ where $a_i<t_i<b_i$ is just
\[
 E_i(\theta)=\big\{x\in C_i:x_i^1(x)/\varepsilon_i+\theta\in T_i\big\}.
\]

For fixed $x\in C_i$, the translation taking $\theta$ in $\T$ to $x_i^1(x)/\varepsilon_i+\theta$ preserves length. Hence the set of phases for which $x\in E_i(\theta)$ has length $|T_i|$. Integrating over $C_i$ and using Fubini's theorem, we get
\[
 \int_{\T}\nu(E_i(\theta))\,d\theta
 =\int_{C_i}\left(\int_{\T}{\bf1}_{T_i}
   \big(x_i^1(x)/\varepsilon_i+\theta\big)\,d\theta\right)d\nu(x)
 =|T_i|\,\nu(C_i).
\]
Thus we can choose $\theta_i$ such that the measure of $E_i(\theta_i)$ is at most the above average. Since $|T_i|<\tau$, we have $\nu(E_i(\theta_i))\le\tau\nu(C_i)$.

Set $G_i=C_i\setminus E_i(\theta_i)$ and $G=\bigcup_i G_i$. Then on $G_i$ one has $t_i\in\{a_i,b_i\}$. Since the $C_i$ are disjoint, we get from \eqref{eq:cores}
\begin{equation}\label{eq:exceptional}
 \nu(X\setminus G)
 =\nu\Big(X\setminus\bigcup_i C_i\Big)+\sum_i\nu(E_i(\theta_i))
 \le\sigma+\tau\nu(X).
\end{equation}

\subsection{The integral}
On $G$ we can use the estimates at the endpoints. Since $X\setminus G$ has small measure by \eqref{eq:exceptional}, a uniform bound for the density suffices there.

For any $x\in G_i$, $t_i(x)$ is equal to $a_i$ or $b_i$ and the norm of $D_i(x)$ in \eqref{eq:frozen-matrix} is at most $\eta m/2$. By \eqref{eq:endbound},
\[
 F_P(K(q_i)(x))\le C\eta^{\kappa_P},\qquad
 \kappa_P=
 \begin{cases}
  1/r & \text{if } P=\NN \text{ or } P=\DD,\\
  1   & \text{if } P=\GG.
 \end{cases}
\]
Here the exponent $1/r$ comes from taking the $r$th root in the two Nakano cases. Using \eqref{eq:atlas} to compare the coordinate volume form with $\nu$, we get
\[
 \Phi_P(\Theta_h)(x)=F_P(K(q_i)(x))\dV
 \le C\eta^{\kappa_P}\dV
 \le C\Lambda\eta^{\kappa_P}\,d\nu(x).
\]
The constant $C$ is independent of $i$ since, by Lemma~\ref{lem:pencil}, it depends only on $M,n,r$. Integrating over the disjoint sets $G_i$, we obtain
\[
 \int_G\Phi_P(\Theta_h)
 =\sum_i\int_{G_i}\Phi_P(\Theta_h)
 \le C\Lambda\eta^{\kappa_P}\nu(G)
 \le C\Lambda\eta^{\kappa_P}\nu(X).
\]

For the integral over $X\setminus G$, we apply Proposition~\ref{pr:bound}. Since $\det h=\det h_0$, one has
\[
 \tr_E\Theta_h=\Theta_{\det h}=\Theta_{\det h_0}=\omega,
\]
and hence $\Phi_P(\Theta_h)\le r^{-n}\omega^n/n!=r^{-n}\,d\nu$. By \eqref{eq:exceptional}, we get
\[
 \int_{X\setminus G}\Phi_P(\Theta_h)
 \le r^{-n}\nu(X\setminus G)
 \le r^{-n}\big(\sigma+\tau\nu(X)\big).
\]
Combining the above two inequalities and using \eqref{eq:functional}, we obtain
\begin{equation}\label{eq:total}
 \begin{aligned}
 (2\pi)^n J_P(h)
 &=\int_G\Phi_P(\Theta_h)+\int_{X\setminus G}\Phi_P(\Theta_h)\\
 &\le C\Lambda\eta^{\kappa_P}\nu(X)+r^{-n}\big(\sigma+\tau\nu(X)\big).
 \end{aligned}
\end{equation}

Note that the sets $G_i$ and the metric $h$ depend on $\eta,\sigma,\tau$, whereas $C$, $\Lambda$ and $\nu(X)$ are independent of these parameters by the choice of the constants in \eqref{eq:atlas}. We may therefore take $\eta$ so small that the first term on the right-hand side of \eqref{eq:total} is less than $(2\pi)^n\epsilon_0/2$. We then take $\sigma$ and $\tau$ so small that the second term is less than the same number.

With these parameters fixed, we choose the wavelengths and the phases as above. The resulting metric $h$ satisfies $\|h-h_0\|_{C^1}<\delta$ and $J_P(h)<\epsilon_0$.

By taking $\epsilon_0=\delta=1/\ell$ for each positive integer $\ell$, we obtain a sequence of Hermitian metrics $h_\ell\in\HH_P(E)$ such that
\[
 \det h_\ell=\det h_0,\qquad
 \|h_\ell-h_0\|_{C^1}<1/\ell,\qquad
 0<J_P(h_\ell)<1/\ell.
\]
Thus $h_\ell\to h_0$ in $C^1$ and $J_P(h_\ell)\to0$, which proves \eqref{eq:main}. Moreover, $\Phi_P(\Theta_h)$ is everywhere positive for any $h\in\HH_P(E)$, so that $J_P(h)>0$. Hence the infimum is zero and is not attained in $\HH_P(E)$. \hfill$\square$

\noindent\textbf{Acknowledgments.}
Xueyuan Wan was supported by the National Key R\&D Program of China (Grant No.~2024YFA1013200) and the National Natural Science Foundation of China (Grant No.~12671100). The author used ChatGPT as auxiliary tools in this work.
The author completed and verified all mathematical arguments and
takes full responsibility for the content of this paper.

\end{document}